\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=29mm,top=28mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={},pdftitle={Power set quotients at a fixed threshold and the Katowice problem}]{hyperref}
\makeatletter
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\quad}
\makeatother
\renewenvironment{abstract}
  {\par\medskip\noindent\textbf{Abstract}\par\nobreak\smallskip\noindent\ignorespaces}
  {\par\medskip}
\setlist{nosep,leftmargin=2em}
\newtheoremstyle{result}{7pt}{7pt}{\itshape}{}{\bfseries}{}{.55em}{\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\newtheoremstyle{upright}{7pt}{7pt}{\normalfont}{}{\bfseries}{}{.55em}{\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{upright}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{question}{Question}[section]
\newcommand{\Pow}{\mathcal P}
\newcommand{\B}{\mathbb B}
\newcommand{\U}{\mathbb U}
\newcommand{\kk}{\kappa}
\newcommand{\eqk}{=_{\kk}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\diff}{\mathbin{\triangle}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\im}[1]{\Phi(#1)}
\newcommand{\pr}[1]{\Psi(#1)}

\newcommand{\AuthorName}{Márton Hraboczki}
\newcommand{\PaperDate}{January 1, 2027}
\hypersetup{pdfauthor={\AuthorName}}
\begin{document}
\begin{center}
{\fontsize{17}{19.5}\selectfont\bfseries Power set quotients at a fixed threshold\\
and the Katowice problem\par}
\vskip 10pt
{\large\AuthorName\par}
\vskip 4pt
{\normalsize\PaperDate\par}
\end{center}

\begin{abstract}
For each infinite cardinal $\kk$, the isomorphism type of the Boolean
algebra $\Pow(X)/[X]^{<\kk}$ determines the cardinality of $X$ whenever $\abs X\geq\kk$.
More precisely, in ZFC, for all sets $X$ and $Y$ with
$\abs X,\abs Y\geq\kk$, we have
$\Pow(X)/[X]^{<\kk}\cong\Pow(Y)/[Y]^{<\kk}$ if and only if $\abs X=\abs Y$.
If $\abs X>\kk$, the algebra also determines $\kk$.
The main case compares a singular cardinal $\kk$ with a
larger set at threshold $\kk$. We extend the diagonal argument of
Poór and Zhang using one test for the existence of disjoint
representatives and a pairing argument within rows. Over ZF, a right inverse
of the quotient map on $\omega$ alone rules out an isomorphism
between the quotients of $\omega$ and $\omega_1$ modulo finite sets.
Partial selection of infinite fragments suffices at length $\omega_1$
if representatives are available for countable sequences. In ZF alone such an isomorphism would give an uncountable set
of reals containing no nonempty perfect subset. Every subset
invariant under finite changes would be relatively $F_\sigma$
and $G_\delta$ in this set.
\end{abstract}

\begingroup\small
\noindent\textbf{AI disclosure}\par\nobreak
\noindent The proofs and the manuscript were developed using GPT-6.3. Claude was used for critical review and local corrections.\par
\endgroup
\medskip

\begingroup\small
\par\endgroup

\setcounter{tocdepth}{1}
\medskip
\pdfbookmark[1]{Contents}{tocpage}
\begin{center}\textsc{Contents}\end{center}
\begingroup\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.1em}}
\renewcommand{\numberline}[1]{\makebox[2.1em][l]{#1.}}
\@starttoc{toc}
\makeatother
\endgroup

\clearpage
\section{The boundary case}

For a set $X$ and an infinite cardinal $\kk\leq\abs X$, write
\[
  \B_\kk(X)=\Pow(X)/[X]^{<\kk},\qquad \U_\kk=\B_\kk(\kk).
\]
Here $A\eqk B$ means $\abs{A\diff B}<\kk$. We call sets of size
$<\kk$ small. We work in ZFC until Section~\ref{choice}.

\begin{thm}\label{main}
For every infinite cardinal $\kk$ and all sets $X$ and $Y$ with
$\abs X,\abs Y\geq\kk$,
\[
  \Pow(X)/[X]^{<\kk}\cong \Pow(Y)/[Y]^{<\kk}
  \quad\Longleftrightarrow\quad \abs X=\abs Y.
\]
\end{thm}

For regular $\kk$, the Balcar--Frankiewicz reduction
\cite{BF} leaves only $\lambda=\kk$ and $\mu=\kk^+$ when
$\lambda<\mu$ \cite[Theorem 2.5]{LM}. Poór and Zhang \cite{PZ}
settle this pair at $\kk=\omega$. See also \cite{Rod} for the
cardinality theorem modulo finite sets. For arbitrary $\kk$, the
solution of Comfort's problem C6 recorded in \cite{TBE} treats the
case where both base cardinals strictly exceed their respective
thresholds. We give a proof covering the boundary
$\lambda=\kk<\mu$ for all $\kk$.

For example, Theorem~\ref{main} separates
\[
  \Pow(\aleph_\omega)/[\aleph_\omega]^{<\aleph_\omega}
  \quad\text{and}\quad
  \Pow(\aleph_{\omega+1})/[\aleph_{\omega+1}]^{<\aleph_\omega}.
\]
Both ideals in this display discard sets of size below $\aleph_\omega$.
If instead each ideal discards all sets smaller than its own base
cardinal, the problem becomes the comparison of two uniform
algebras \cite[Problem 2]{Ny}. By Corollary~\ref{both} this is
the only comparison left by our classification.

The proof starts from the row and column construction of
\cite[Sections 2--3]{CDH} and the opposite membership decisions in
\cite[Lemmas 0.1--0.3]{PZ}. Two difficulties arise at a singular
threshold. First, an almost disjoint family of size $\kk$ can fail
to have disjoint representatives. Theorem~\ref{disj} gives one
prescription of traces that detects this failure on every subfamily.
Second, errors of size $<\kk$ in fewer than $\kk$ rows can together
have size $\kk$. Lemma~\ref{split} bounds the total error by counting
disjoint pairs of points.

Sections~\ref{choice} and~\ref{klus} revisit the countable case in
ZF. The argument works with classes and makes the required choices
explicit. In particular, Theorem~\ref{zf} applies when one can choose
representatives for countably many classes and infinite fragments
on an uncountable subsequence of each disjoint $\omega_1$-sequence.
Theorem~\ref{necessary} describes the obstruction to this last choice
in terms of a $K$-Lusin set.

\section{Simultaneous traces and disjoint representatives}\label{trace}

\begin{defn}
A family $(S_i:i\in I)$ on a set $Y$ has the \emph{trace property at
$\kk$} if, for every choice of $Z_i\subseteq S_i$, some $Z\subseteq Y$
satisfies $Z\cap S_i\eqk Z_i$ for all $i\in I$.
\end{defn}

For positive sets, this is the strong Q condition \cite{St} with
the finite ideal replaced by the
ideal of small sets. It implies that $S_i\cap S_j$ is small for
distinct $i,j$, by prescribing the full trace on one set and the
empty trace on the other.

\begin{lem}[Transport of traces]\label{transfer}
Suppose $\Phi:\B_\kk(X)\to\B_\kk(Y)$ is an isomorphism and $(C_i:i\in I)$
is a disjoint family in $X$. Arbitrary representatives $S_i$ of
$\Phi([C_i])$ have the trace property at $\kk$.
\end{lem}
\begin{proof}
Given $Z_i\subseteq S_i$, take $H_i\subseteq C_i$ representing
$\Phi^{-1}([Z_i])$. Any representative of $\Phi([\bigcup_i H_i])$
works, since $(\bigcup_i H_i)\cap C_j=H_j$. This uses only preservation of
binary meets. In the countable case this is the observation of
Szymański and Zhou recorded in \cite[p.~730]{St} and
\cite[Lemma 0.3]{PZ}.
\end{proof}

\begin{thm}[Disjoint representatives]\label{disj}
Let $\abs I\leq\kk$. The family $(S_i:i\in I)$ has the trace property
at $\kk$ if and only if there are pairwise disjoint $D_i\subseteq S_i$
with $D_i\eqk S_i$. In fact, there is one prescription
$(Z_i\subseteq S_i:i\in I)$ such that for every $J\subseteq I$,
realizing this prescription on $J$ suffices for the trace property on $J$.
\end{thm}
\begin{proof}
Disjoint representatives suffice, since we can take the union of
the prescribed traces restricted to those representatives. Identify
$I$ with an initial ordinal at most $\kk$.

If $\kk$ is regular, it suffices to ensure that the prescribed traces
disagree on $\kk$ points of each intersection of size at least $\kk$.
There are at most $\kk$ such pairs. For each pair request $\kk$
points from its intersection, and process all individual requests in
an order of length at most $\kk$, picking a fresh point each time.
Mark the points for the smaller index and leave them unmarked for the
larger one. Take the marked points of $i$ as $Z_i$. If these traces
are realized on $J$, every pair in $J$ has small intersection.
Removing all earlier intersections from each set in $J$ then suffices
by regularity.

Suppose $\kk$ is singular and $\theta=\cf\kk$. Choose strictly increasing
infinite cardinals $\rho_a<\kk$, $a<\theta$, cofinal in $\kk$, with
$\sum_{b<a}\rho_b<\rho_a$. Write $I_a=I\cap\rho_a$. At stage $a$
choose disjoint sets of size $\rho_a$, one in each intersection
$S_i\cap S_j$ of size at least $\rho_a$ with $i<j$ in $I_a$.
Avoid also every point used earlier. This is possible by processing
at most $\rho_a$ individual requests in initial ordinal order, since
fewer than $\rho_a$ points have been used at each choice. Use the same
marking convention at every stage.

Let $Z$ realize the marks on $J$. For each $i\in J$ choose $a(i)$
such that $i<\rho_{a(i)}$ and
$\abs{(Z\cap S_i)\diff Z_i}<\rho_{a(i)}$. For distinct $i,j\in J$,
put $a=\max\{a(i),a(j)\}$. Then
\begin{equation}\label{intersection}
                \abs{S_i\cap S_j}<\rho_a.
\end{equation}
Otherwise the $\rho_a$ witnesses picked for this pair at stage $a$
would be covered by two error sets of size less than $\rho_a$.
Order $J$ by increasing $a(i)$, breaking ties by index. Remove from
each $S_i$ all intersections with predecessors. There are at most
$\rho_{a(i)}$ predecessors, and \eqref{intersection} bounds the cost
of each by $\rho_{a(i)}$. Thus we delete at
most $\rho_{a(i)}\cdot\rho_{a(i)}=\rho_{a(i)}<\kk$ points at $i$.
\end{proof}

\begin{cor}[A numerical criterion]\label{criterion}
If $\kk$ is singular and $\abs I\leq\kk$, disjoint representatives
exist precisely when there are infinite cardinals $\eta_i<\kk$ with
$\abs{S_i\cap S_j}\leq\max\{\eta_i,\eta_j\}$ for all distinct $i,j$.
\end{cor}
\begin{proof}
Bound the sizes of the deletions for necessity. Conversely choose
$a(i)$ with $i,\eta_i<\rho_{a(i)}$ and apply the final ordering
argument of Theorem~\ref{disj}.
\end{proof}

\begin{rem}[Why the trace hypothesis matters]\label{counter}
Let $\kk$ be singular, $\theta=\cf\kk$, and let $(\lambda_i:i<\theta)$
be a strictly increasing sequence of infinite cardinals cofinal in
$\kk$. For each $\beta<\theta^+$ choose
an injection $e_\beta:\beta\to\theta$. Give each pair $\alpha<\beta$
a private set of $\lambda_{e_\beta(\alpha)}$ points and place these
points in $S_\alpha$ and $S_\beta$ only. Add to each $S_\alpha$ a
private set of size $\kk$. The total size is $\kk$, and distinct sets
meet in fewer than $\kk$ points. If small deletions made the family
disjoint, $\theta^+$ many indices would have their deletion sizes
bounded by one $\lambda_i$. Pick one of these indices $\beta$ with $\theta$ predecessors in
the same set. Their images under $e_\beta$ are unbounded in $\theta$,
so some such $\alpha$ satisfies $\lambda_{e_\beta(\alpha)}>\lambda_i$. The two deletion sets cannot
cover their intersection.
\end{rem}

\section{Two consequences of a hypothetical isomorphism}\label{two}

Suppose $\abs X>\kk$ and
$\Phi:\B_\kk(X)\longrightarrow\U_\kk$ is an isomorphism. Use $\Phi$
and $\Psi$ also for arbitrary maps on representatives inducing the
isomorphism and its inverse. Each equality of classes is an equality
of representatives modulo sets of size $<\kk$. We write the weaker
bound $\leq\kk$ explicitly.

\begin{lem}[Anti-diagonalization]\label{anti}
For every $f:X\to\kk$ there is $B\subseteq\kk$ such that
\[
  \abs{\pr{B}\diff f^{-1}[\kk\setminus B]}\leq\kk .
\]
\end{lem}
\begin{proof}
Put $F_i=f^{-1}[\{i\}]$ for $i<\kk$. By
Lemma~\ref{transfer} and Theorem~\ref{disj} choose pairwise disjoint
representatives $V_i$ of the images of the $F_i$. Replace $V_i$ by
$V_i\setminus(i+1)$, discarding the ordinals at most $i$. This is a small change.
Decide membership of $m<\kk$ in $B$ in increasing order. When $m\in V_i$,
put $m$ in $B$ precisely if $i\notin B$. There is at most one such
$i$, and $i<m$. Leave points outside all $V_i$ out of $B$.
For every $i$, the two sets in the displayed difference agree modulo
small sets on $F_i$. Their total difference has size at most
$\kk\cdot\kk=\kk$.
\end{proof}

Partition $X$ into $(X_i:i<\kk)$ with $\abs{X_i}=\abs X$. By the
same two results take disjoint representatives $Y_i=\Phi(X_i)$,
each of size $\kk$. We do not require the $Y_i$ to cover $\kk$.
For $x\subseteq\kk$ write
\[
      X(x)=\bigcup_{i\in x}X_i,\qquad
      Y(x)=\bigcup_{i\in x}Y_i .
\]
On each $X_i$, the sets $\pr{Y(x)}$ and $X(x)$ agree up to a small
set. Consequently
\begin{equation}\label{row}
       \abs{\pr{Y(x)}\diff X(x)}\leq\kk
       \qquad(x\subseteq\kk).
\end{equation}
This estimate allows the error set to depend on $x$.

Choose $\kk^+$ disjoint sets of size $\kk$ in $X$. By
Lemma~\ref{transfer} their images have representatives
$(S_\xi:\xi<\kk^+)$ in $\kk$, each of size $\kk$, with the trace
property. These are sets of \emph{row indices}. They will prescribe
which rows to visit.

\begin{lem}[Lifting transversals]\label{lift}
There are pairwise disjoint $D_\xi\subseteq X(S_\xi)$ and sets
$T_\xi=\{t_{\xi i}:i\in S_\xi\}$, with $t_{\xi i}\in Y_i$, such that
\[
  \abs{D_\xi}=\kk,\qquad \im{D_\xi}\eqk T_\xi .
\]
For every sequence $H_\xi\subseteq D_\xi$ there is one $x\subseteq\kk$
satisfying
\begin{equation}\label{track}
 H_\xi\eqk D_\xi\cap X(x)
 \quad\text{for all but at most $\kk$ indices $\xi$.}
\end{equation}
\end{lem}
\begin{proof}
At stage $\xi$ let $A=X(S_\xi)\setminus\bigcup_{\eta<\xi}D_\eta$.
At most $\kk$ points have been removed. For each $i\in S_\xi$,
$A\cap X_i$ still has size $\abs X$, so $\im{A}\cap Y_i$ has size
$\kk$. Choose $t_{\xi i}$ from this intersection. Set
$D_\xi=A\cap\pr{T_\xi}$. Its image agrees with $T_\xi$ modulo a
small set, so $\abs{D_\xi}\geq\kk$. On the other hand,
$\im{D_\xi\cap X_i}\eqk T_\xi\cap Y_i$ represents zero for every
$i$. Thus $\abs{D_\xi\cap X_i}<\kk$ for every $i$, and
$\abs{D_\xi}\leq\kk$. This closes the recursion.

Given $H_\xi\subseteq D_\xi$, let
\[
    z_\xi=\{i\in S_\xi:t_{\xi i}\in\im{H_\xi}\}.
\]
Choose $x$ with $x\cap S_\xi\eqk z_\xi$ simultaneously for all $\xi$.
As $T_\xi$ has just one point in each of its occupied rows,
\[
  \im{H_\xi}\eqk T_\xi\cap Y(x),\qquad
  H_\xi\eqk D_\xi\cap\pr{Y(x)} .
\]
The single error set in \eqref{row} meets at most $\kk$ of the
disjoint $D_\xi$. This gives \eqref{track}.
\end{proof}

\begin{lem}[Splitting the rows]\label{split}
For all but at most $\kk$ indices $\xi$, the set $D_\xi$ meets
$\kk$ different rows. In fact the points of $D_\xi$ lying in its
non-singleton rows form a small set.
\end{lem}
\begin{proof}
Inside every $D_\xi\cap X_i$ choose a maximal family of disjoint
two-element sets and put one point of each pair into $H_\xi$, with
no other points in $H_\xi$. Use \eqref{track} for this single sequence.
For each index where the conclusion holds, every pair contributes
one point to $H_\xi\diff(D_\xi\cap X(x))$. Thus there are fewer than
$\kk$ pairs at this index. Each row of size at least two contains
at least one such pair and at most one unpaired point, so these rows
contain at most three times the number of pairs. The remaining
$\kk$ points occupy distinct rows.
\end{proof}

\section{Separation and classification}\label{class}

\begin{prop}\label{boundary}
If $\abs X>\kk$, then $\B_\kk(X)\not\cong\U_\kk$.
\end{prop}
\begin{proof}
With the preceding notation, define $f:X\to\kk$ by
\[
     f(d)=t_{\xi i}\qquad(d\in D_\xi\cap X_i)
\]
and give $f$ any value elsewhere. Disjointness of the $D_\xi$ makes this
unambiguous. For
$B\subseteq\kk$ put $z_\xi=\{i\in S_\xi:t_{\xi i}\in B\}$ and choose
$x\subseteq\kk$ realizing all these traces modulo small sets.
We have $B\cap T_\xi\eqk Y(x)\cap T_\xi$ for every $\xi$, whence
\[
  \pr B\cap D_\xi\eqk\pr{Y(x)}\cap D_\xi
                  \eqk X(x)\cap D_\xi
\]
for all but at most $\kk$ indices by \eqref{row}. For each of these
indices satisfying Lemma~\ref{split}, the sets $X(x)\cap D_\xi$ and
$f^{-1}[B]\cap D_\xi$ agree except on a small set. Indeed the exceptional
indices in $(x\cap S_\xi)\diff z_\xi$ account for fewer than $\kk$
points in singleton rows, and all other occupied rows together contain
fewer than $\kk$ points. Thus
\[
     \pr B\cap D_\xi\eqk f^{-1}[B]\cap D_\xi
\]
on $\kk^+$ disjoint sets of size $\kk$. For every $B$ the agreement set for $\pr B$ and $f^{-1}[B]$
therefore has size at least $\kk^+$. This is precisely
$\pr B\diff f^{-1}[\kk\setminus B]$, which contradicts
Lemma~\ref{anti} for its chosen $B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Every bijection between base sets carries the ideal of small sets
onto the corresponding ideal and hence induces an isomorphism of
the quotients. This proves the reverse implication and allows us to
take $X=\lambda$ and $Y=\mu$ to be cardinals in the forward implication.

Suppose $\lambda$ is least such that
$\B_\kk(\lambda)\cong\B_\kk(\mu)$ for some $\mu>\lambda$.
Proposition~\ref{boundary} gives $\lambda>\kk$.
The principal ideal below a nonzero class $[A]$ is isomorphic to
$\B_\kk(\abs A)$ by restriction. Every representative of that class
has the same cardinality, since modifying a set of size at least
$\kk$ by fewer than $\kk$ points preserves its size. Thus any corresponding nonzero
classes with at least one representative of size less than $\lambda$
have equally large representatives, by minimality of $\lambda$.

For each $\alpha<\lambda$ choose a representative $B_\alpha$ of the
image of $[\alpha]$, using the empty set for the zero class. Their
union has size at most $\lambda$. Its complement $C$ in $\mu$ has
size $\mu$. If $[D]$ is the preimage of $[C]$, then
$\abs{D\cap\alpha}<\kk$ for every $\alpha<\lambda$. Hence
$\abs D\leq\kk$, since otherwise the first $\kk$ elements of $D$
would lie below its next element. This contradicts the preceding
size comparison.
\end{proof}

\begin{cor}[Cardinality preservation]\label{aut}
Every automorphism of $\B_\kk(\lambda)$ preserves the cardinality of
the representatives of nonzero elements. For $\kk\leq\rho\leq\lambda$
it induces an automorphism of $\B_\rho(\lambda)$.
\end{cor}
\begin{proof}
Apply Theorem~\ref{main} to the two isomorphic principal ideals.
The ideal of classes represented by sets of size $<\rho$ is invariant
in both directions, so the automorphism descends to its quotient.
\end{proof}

\begin{cor}[Two thresholds]\label{both}
Suppose $\kk\leq\lambda$, $\tau\leq\mu$ are infinite cardinals and
$\B_\kk(\lambda)\cong\B_\tau(\mu)$. If at least one of the inequalities
is strict, then $\kk=\tau$ and $\lambda=\mu$.
\end{cor}
\begin{proof}
Call a nonzero element homogeneous if all nonzero principal ideals
below it, including its own, are mutually isomorphic. By
Theorem~\ref{main} the homogeneous elements are precisely those
represented by sets of size equal to the threshold. In particular
the top elements are either both homogeneous or both inhomogeneous.
Under our hypothesis both inequalities must therefore be strict.

The threshold can now be read from the order. The least size of
a family of homogeneous elements with no homogeneous upper bound
is $\kk^+$. Indeed, the union of representatives of a nonempty
family of size at most $\kk$ has size $\kk$. Conversely, take
$\kk^+$ disjoint sets of size $\kk$ in $\lambda$. A homogeneous
upper bound would have a representative of size $\kk$ meeting
every one of them. This is impossible. The same invariant on the
other side equals $\tau^+$, so $\kk=\tau$. Theorem~\ref{main}
then gives $\lambda=\mu$.
\end{proof}

By Stone duality, the space of ultrafilters on $\lambda$ all of
whose members have size at least $\kk$ thus determines both
cardinals when $\kk<\lambda$. In particular such a space cannot
be homeomorphic to the space of uniform ultrafilters on any cardinal.

\section{How much choice is needed in the countable case?}\label{choice}

We now work in ZF. We address the Boolean formulation of
\cite[Problem $1'$]{Ny}, also discussed in \cite[Question 36]{HvM}.
The topological formulation requires separate care, since ZF alone
does not ensure the existence of free ultrafilters. In this section
a class is an element of $\U_\omega$, and all isomorphisms act on
classes. Write $=^*$ and $\subseteq^*$ for equality and inclusion modulo
finite sets. A
\emph{representative} of $a$ is a set $S$ with $[S]=a$. A
\emph{fragment} of $a$ is an infinite set $S$ with $[S]\leq a$.

Consider the following statements.
\begin{description}[leftmargin=2.9em,style=nextline]
\item[\textup{(C)}] Every countable sequence of pairwise disjoint nonzero
classes has a sequence of representatives.
\item[\textup{(P)}] For every sequence $(a_\xi:\xi<\omega_1)$ of pairwise
disjoint nonzero classes there are an uncountable $I\subseteq\omega_1$
and a sequence $(S_\xi:\xi\in I)$ of fragments of the corresponding
classes.
\end{description}

In (C) we may include zero terms by using the empty set. In fact (C)
gives representatives for any countable sequence of classes. Transport
the $n$th class to the $n$th member of a fixed partition of $\omega$
into infinite sets by the increasing enumeration and then pull the
chosen representative back. The next lemma uses the same idea
with almost disjoint ranges.

\begin{lem}\label{partial}
Assume \textup{(P)}. Suppose $I\subseteq\omega_1$ is uncountable and
$(S_\xi:\xi\in I)$ is a given almost disjoint family of infinite
subsets of $\omega$. Every sequence $(d_\xi:\xi\in I)$ of nonzero
classes has fragments on an uncountable subset of $I$.
\end{lem}
\begin{proof}
Let $e_\xi$ enumerate $S_\xi$ in increasing order. The operation
$[D]\mapsto[e_\xi[D]]$ is well defined without selecting $D$.
The resulting classes are disjoint, and the order type of $I$ is
$\omega_1$. Apply (P) and take inverse images of the fragments under
the corresponding $e_\xi$. Only finitely many points of each
fragment can be outside $S_\xi$.
\end{proof}

\begin{thm}[Partial selection]\label{zf}
In $\mathrm{ZF}+\mathrm{(C)}+\mathrm{(P)}$ we have
$\B_\omega(\omega_1)\not\cong\U_\omega$.
\end{thm}
\begin{proof}
Identify $\omega_1\times\omega$ with $\omega_1$ using
$(\alpha,n)\mapsto\omega\cdot\alpha+n$. Each value is countable
and ordinal division by $\omega$ gives the inverse. Suppose $\Phi$
maps the quotient on this product isomorphically to $\U_\omega$,
with inverse $\Psi$. Denote the
columns by $C_\alpha=\{\alpha\}\times\omega$ and the rows by
$X_n=\omega_1\times\{n\}$. By (C) choose representatives $R_n$ of
$\Phi([X_n])$ and make them disjoint by finite deletions.

\smallskip\noindent\emph{Row unions.}
For $x\subseteq\omega$ put $R(x)=\bigcup_{n\in x}R_n$ and define
\[
  N_x=\{\alpha<\omega_1:
    \Psi([R(x)])\wedge[C_\alpha]\ne[\{\alpha\}\times x]\}.
\]
Each $N_x$ is countable. For this single $x$ take a representative
of $\Psi([R(x)])$. It differs from $\omega_1\times x$ on a finite
set in each row. Enumerating each such set in ordinal order enumerates
the errors by a subset of $\omega\times\omega$. Their projection
contains $N_x$. The definition of $N_x$ itself uses no representatives.
We will use countability of each $N_x$ separately. The proof never requires a bound on a countable subset of
$\omega_1$.

\smallskip\noindent\emph{Choosing the points for the diagonal.}
Use (P) to take infinite $S_\xi$ below $\Phi([C_\xi])$ for $\xi$ in
an uncountable $I\subseteq\omega_1$. Recursively choose $\alpha_\xi$
as the least ordinal below $\omega_1$ outside $N_{S_\xi}$ and distinct
from all earlier choices. At this step the earlier values form the image of a subset of the
countable ordinal $\xi$. Their union with $N_{S_\xi}$ is countable,
and the least available ordinal is uniquely determined. The disjoint classes
\[
       u_\xi=\Phi([C_{\alpha_\xi}])\wedge[R(S_\xi)]
            =\Phi([\{\alpha_\xi\}\times S_\xi])
\]
are nonzero. Apply (P) again. On an uncountable $I'\subseteq I$
obtain infinite $L_\xi\subseteq R(S_\xi)$ with $[L_\xi]\leq u_\xi$,
intersecting with $R(S_\xi)$ if necessary. Each $L_\xi$ meets each
$R_n$ in a finite set since columns and rows meet in singletons.
Consequently
\[
 H_\xi=\{n\in S_\xi:L_\xi\cap R_n\ne\varnothing\}
\]
is infinite. Set $f(\alpha_\xi,n)=\min(L_\xi\cap R_n)$ for
$\xi\in I'$ and $n\in H_\xi$, and set $f=0$ elsewhere.

\smallskip\noindent\emph{The opposite bit.}
Use (C) for the classes of the images of the fibres of $f$. As in
Lemma~\ref{anti}, make their representatives disjoint, delete the
first $k+1$ integers from the representative for value $k$, and
recursively construct $B\subseteq\omega$ with the opposite bit on
this representative to the bit assigned to $k$. Take one representative
$A$ of $\Psi([B])$. Each fibre has finitely many errors. Enumerate
these by the fixed lexicographic well-order on $\omega_1\times\omega$.
Outside a countable set $M$ of columns we have, for every $n$,
\begin{equation}\label{opposite}
       (\alpha,n)\in A\ \Longleftrightarrow\ f(\alpha,n)\notin B.
\end{equation}

\smallskip\noindent\emph{Combining only fragments.}
For $\xi\in I'$ take the least $b_\xi\in\{0,1\}$ such that
\[
 Z_\xi=\{n\in H_\xi:\mathbf 1_A(\alpha_\xi,n)=b_\xi\}
\]
is infinite. Since $Z_\xi\subseteq S_\xi$, the class $\Psi([Z_\xi])$
is nonzero below $[C_\xi]$. Identify it with a class $d_\xi$ on
$\omega$ by restriction to this column. Restriction to one column and projection onto $\omega$ induce
a map on classes, so this definition needs no sequence of
representatives. The $d_\xi$ need not be disjoint after projection.
Apply Lemma~\ref{partial} using the actual sets $S_\xi$ to
obtain infinite $V_\xi$ with $[V_\xi]\leq d_\xi$ on an uncountable
$J\subseteq I'$. Put $V=\bigcup_{\xi\in J}\{\xi\}\times V_\xi$ and
take one representative $x$ of $\Phi([V])$. Then
\begin{equation}\label{overlap}
  0<[x\cap S_\xi]=\Phi([\{\xi\}\times V_\xi])\leq[Z_\xi]
           \qquad(\xi\in J).
\end{equation}
Indeed, intersect first with $\Phi([C_\xi])$, which contains
$[S_\xi]$. The surviving class is already below $[Z_\xi]$.

Since $\xi\mapsto\alpha_\xi$ is injective and $M\cup N_x$ is
countable, choose $\xi\in J$ with $\alpha=\alpha_\xi$ outside that
union. Since $\alpha\notin N_{S_\xi}$ as well,
\[
 [L_\xi\cap R(x)]\leq
 \Phi([\{\alpha\}\times(x\cap S_\xi)]).
\]
By \eqref{overlap}, $x\cap S_\xi$ is infinite and almost contained
in $Z_\xi$. Thus $A$ has bit $b_\xi$ almost everywhere on this
column section. Its image under $\Phi$ lies below $[B]$ if
$b_\xi=1$ and below $\neg[B]$ otherwise. Hence $B$ has bit $b_\xi$
almost everywhere on $L_\xi\cap R(x)$. For the infinitely
many $n\in x\cap Z_\xi$, the points $f(\alpha,n)$ are distinct
members of $L_\xi\cap R(x)$. Thus all but finitely many of them
contradict \eqref{opposite}.
\end{proof}

\begin{cor}\label{nyikos}
In ZF a right inverse of $\Pow(\omega)\to\U_\omega$ rules out the
isomorphism. So does choice for families of at most $\omega_1$
nonempty countable sets of reals.
\end{cor}
\begin{proof}
Either hypothesis gives (C) and (P). For the second, each equivalence
class is countable since finite symmetric differences of any one
member enumerate it.
\end{proof}

This answers the algebraic version of the one-sided choice
scenario in Nyikos's discussion following Problem $1'$
\cite[pp.~1--2]{Ny}. There is no assumption of a right inverse on
the $\omega_1$ side. We leave the relative strengths of the
selection principles open.

\begin{prop}[Invariant subsets in ZF]\label{psp}
In ZF an isomorphism $\B_\omega(\omega_1)\cong\U_\omega$ would
yield an uncountable $E\subseteq 2^\omega$ invariant under finite
changes. Every subset of $E$ invariant under finite changes would
be both relatively $F_\sigma$ and relatively $G_\delta$. Moreover,
$E$ would contain no nonempty perfect subset.
\end{prop}
\begin{proof}
Identify subsets of $\omega$ with their characteristic functions.
Let $E$ be the union of the equivalence classes $c_\alpha=\Phi([C_\alpha])$
for $\alpha<\omega_1$. Its index map is onto $\omega_1$, so $E$ is
uncountable. The classes $c_\alpha$ are exactly the orbits of finite
changes on $E$.

An invariant subset is the union $E_J$ of the classes indexed by
some $J\subseteq\omega_1$. Fix one representative $B$ of
$\Phi([J\times\omega])$. For $S\in E$ we have
\[
  S\in E_J\ \Longleftrightarrow\ S\subseteq^* B,\qquad
  S\notin E_J\ \Longleftrightarrow\ S\cap B\text{ is finite}.
\]
Indeed each column is contained in $J\times\omega$ or disjoint
from it, and every $S$ is infinite. Both conditions are $F_\sigma$,
by fixing a cutoff beyond which the indicated bits agree with the
constraint. This uses a single representative for the given $J$.

Suppose $K\subseteq E$ is nonempty and perfect. There is a continuous
map $j:2^\omega\to K$ whose values on distinct arguments differ at
infinitely many coordinates. To construct it, work in the tree of
prefixes of $K$. At each step extend every current node in two incomparable
ways. Refine each pair of resulting nodes so they differ at a
coordinate beyond the previous level length. This is possible since every nonempty basic part of $K$
has splitting nodes arbitrarily far out. Process the finitely many
pairs in order, preserving earlier differences, and extend to a
common length. Take the first suitable finite configuration in a
fixed enumeration at each step. Closedness puts all resulting
branches in $K$.

Let $D$ be the countable dense set of eventually zero reals. The set of all finite changes of members of $j[D]$ has inverse
image exactly $D$ under $j$. Hence $D$ is $G_\delta$. Even in ZF
this is impossible. Given dense open sets with intersection $D$, extend a
finite string at step $n$ by first appending a one and then taking
the first extension whose cylinder is contained in the $n$th open
set. The resulting branch belongs to the intersection and has
infinitely many ones.
\end{proof}

\section{A restriction on countable traces in ZF}\label{klus}

There is a way to locate the failure of partial selection more
precisely. A $K$-Lusin subset of Baire space is an uncountable set
whose intersection with each compact set is countable \cite{BH}.
We use this definition in ZF. Countability means the existence of
an injection into $\omega$. Let $E_0$ on $\omega^\omega$ denote
eventual equality.

\begin{thm}\label{necessary}
Assume ZF and \textup{(C)}. If $\B_\omega(\omega_1)\cong\U_\omega$,
then both of the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a monotone cofinal map
\[
  (\omega^\omega,\leq^*)\longrightarrow
           ([\omega_1]^{\leq\aleph_0},\subseteq),\qquad f\longmapsto K_f,
\]
where $\leq^*$ denotes eventual domination. For each $\alpha<\omega_1$,
$\{f:\alpha\in K_f\}$ is a dense $G_\delta$ set.
\item There is an $E_0$-invariant $K$-Lusin set $L\subseteq\omega^\omega$
with no uncountable well-orderable subset. For every $f$ the
set of $u\in L$ with $u\leq^* f$ is countable. Every $E_0$-invariant
subset of $L$ is both relatively $F_\sigma$ and relatively $G_\delta$.
\end{enumerate}
\end{thm}
\begin{proof}
Use $\Phi,\Psi,C_\alpha,X_n,R_n$ from the beginning of the proof of
Theorem~\ref{zf}. Set $Y=\bigcup_nR_n$ and $c_\alpha=\Phi([C_\alpha])$.
Let $r_n:\omega\to R_n$ be the increasing enumeration. Define
\[
 T_f=(\omega\setminus Y)\cup
       \bigcup_{n<\omega}\{r_n(k):k<f(n)\},\qquad
 K_f=\{\alpha:c_\alpha\wedge[T_f]\ne 0\}.
\]
The preimage of $[T_f]$ has a representative finite in each row,
hence countable by the row enumeration in Section~\ref{choice}.
Its projection contains $K_f$. Eventual domination gives inclusion
modulo finite sets for the $T_f$, hence actual inclusion for the $K_f$.

For any countable $F\subseteq\omega_1$, take a set $D$ finite in
each row and infinite on each column from $F$. For instance, fix one
injection of $F$ into $\omega$ and use the tail of each column starting
at its assigned index. A representative of $\Phi([D])$ meets every
$R_n$ in a finite set and so is contained in some $T_f$. Thus
$F\subseteq K_f$.

For $\alpha\in K_{\mathbf 0}$ the set in (i) is all of Baire space.
Otherwise choose, for this single $\alpha$, an infinite representative
$S\subseteq Y$ of $c_\alpha$. Each section $S\cap R_n$ is finite, so
infinitely many are nonempty. The requirement for $f$ is
\[
  (\forall m)(\exists n\geq m)(\exists k<f(n))\ r_n(k)\in S.
\]
For each $m$ the inner condition defines an open dense set. This
proves (i) without making simultaneous choices of codes for the
$G_\delta$ sets.

For (ii), observe that the proof of Theorem~\ref{zf} needs (P) only
for families $(a_\alpha:\alpha\in I)$ with $I\subseteq\omega_1$
uncountable and $0<a_\alpha\leq c_\alpha$. This covers the first
use directly, and the second after reindexing by the distinct
$\alpha_\xi$. For the last use, the transported classes in the
proof of Lemma~\ref{partial} lie below $[S_\xi]\leq c_\xi$.
If every such family admitted partial selection, the same proof
would give a contradiction. Fix a family witnessing failure and
remove $K_{\mathbf 0}$ from its index set $I$. The remaining $I$
is uncountable, since the union of two countable sets is countable
in ZF. For $\alpha\in I$ we now have $a_\alpha\leq c_\alpha\leq[Y]$.

Code each representative $S\subseteq Y$ of any remaining $a_\alpha$
by the real
\[
         u_S(n)=\sum_{\{k:r_n(k)\in S\}}2^k.
\]
The sum is finite, and the set of all these codes, denoted by $L$,
is invariant under eventual equality. Indeed a modified coordinate
still codes a finite subset of its row, and changing finitely many
rows modifies the set by only finitely many points. Conversely
finite changes within $Y$ modify only finitely many coordinates.
Since the classes are disjoint and nonzero, the index is unique.
Every $\alpha\in I$ occurs, by intersecting any one representative
with $Y$. An uncountable well-orderable subset
would either meet uncountably many indices, giving a selection by
least members, or lie over countably many indices. In the latter
case (C) gives one representative at each of these indices, and all
others are obtained by finite changes. This makes the whole set over
those indices countable by one enumeration of the pairs consisting of an index and a finite
change. In particular $L$ itself cannot be countable, as its index
map is onto the uncountable set $I$.

The $E_0$-classes in $L$ are precisely the fibers of the index
map. For any $J\subseteq I$, use one representative of
$\Phi([J\times\omega])$ as in Proposition~\ref{psp}. The same
two tests apply because $a_\alpha\leq c_\alpha$. Decoding $u_S$
to $S\in 2^\omega$ is continuous, since each membership bit uses
only one row coordinate. This proves the assertion about invariant
subsets.

Finally, $u_S\leq^* f$ implies $S\subseteq^* T_{f+1}$, so its index
belongs to the countable set $K_{f+1}$. The same countability
argument applies. Every compact subset of Baire space is pointwise
bounded, by taking maxima of its finite coordinate projections.
\end{proof}

\begin{cor}\label{category}
Under the hypotheses of Theorem~\ref{necessary} there is an
$\omega_1$-indexed family of meager $F_\sigma$ subsets of
$\omega^\omega$ such that each real belongs to all but countably
many members.
\end{cor}
\begin{proof}
Take the sets $\{f:\alpha\notin K_f\}$ from part (i).
\end{proof}

The corollary concerns a well-ordered family of sets. It asserts no
simultaneous sequence of Borel codes. This distinction matters in ZF,
just as a sequence of classes need not come with representatives.

\section{Open questions}

\begin{question}[The Katowice problem in ZF]
Does ZF alone rule out an isomorphism
$\B_\omega(\omega_1)\cong\U_\omega$?
\end{question}
Proposition~\ref{psp} gives a necessary condition in ZF in terms
of invariant subsets of Cantor space.

\begin{question}[Countable selection]
Does $\mathrm{ZF}+\mathrm{(C)}$ already rule out this isomorphism?
\end{question}
Theorem~\ref{zf} also assumes partial selection at length $\omega_1$.
Under (C) alone, a hypothetical isomorphism would yield both the
cofinal map and the $K$-Lusin set of Theorem~\ref{necessary}.

\end{document}